\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,hmargin=1.05in,vmargin=1in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor}
\usepackage[round,authoryear]{natbib}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{163854}
\definecolor{sea}{HTML}{006859}
\hypersetup{pdftitle={Partial separation in multinomial regression},
pdfauthor={Joshua Nunley},colorlinks=true,citecolor=sea,linkcolor=ink,urlcolor=sea}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathcal N}

\newcommand{\1}{\mathbf 1}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\st}{\mathsf{St}}

\allowdisplaybreaks[1]
\newcommand{\fin}{\hfill$\square$\par}

\begin{document}
\title{Partial separation in multinomial regression}
\author{Joshua Nunley}
\date{December 2026}
\maketitle
\begin{abstract}
A multinomial model can lose its finite maximum likelihood estimate well before a linear classifier can separate all the labels. Which classes can already be told apart? We give a matrix test for each pair. Its first threshold governs existence of the estimate, its last governs strict classification, and between them it identifies the groups forced to tie in every weak separator. We obtain the limiting fitted probabilities throughout the noncritical regimes. At the first threshold even approximate likelihood maximizers have diverging norm. For three equally likely independent labels both thresholds are $5/12$ in dimension per observation. With a rare third class and an intercept, the first can approach zero while the last stays bounded away from zero. The model allows fixed-dimensional signal features and independent Gaussian noise coordinates. A matrix Gaussian comparison with a single rotation for all output tests also gives the joint hard margin and the limiting fraction of support vectors.
\end{abstract}

\section{Which classes must stay together?}\label{sec:class}

Consider a sample with three classes. Two are equally common and the third occurs with probability $\epsilon$. Even when the labels are independent of the features, a linear score with an intercept can isolate the rare class at a low dimension per observation. Increasing its scale indefinitely improves the multinomial likelihood. The other two classes may still be deeply intermingled. On those rows, the fitted probabilities of a nearly optimal model must solve a binary problem.

We determine the entire sequence of such splits in a proportional Gaussian model. For fixed class count, one family of finite-dimensional tests describes both the best hard margin and the first appearance of a separating direction for each pair. The likelihood equations have a unique solution up to the first split, with the endpoint excluded. A separate argument at that endpoint resolves divergence of the norm without deciding whether a finite optimizer exists on a given sample.

\subsection{Data and scores}

For each of $n$ observations draw a label $l\in\{1,\ldots,k\}$, a vector of observed features $T\in\R^h$ called marks, and $d$ independent standard normal coordinates. Rows are independent and identically distributed. The noise matrix $X\in\R^{n\times d}$ is independent of the labels and marks. Keep $k\ge2$, $h\ge0$ and the law of $(l,T)$ fixed. Assume
\begin{equation}\label{eq:overlapclass}
 d/n\to\delta\in(0,\infty),\qquad
 0\prec \E TT^\top \text{ finite},\qquad
 \PP(l=j\mid T)>0\quad\text{a.s. for each }j .
\end{equation}
Assume also that the linear span of the marks contains a nonzero constant, or that no nonzero linear combination of them is almost surely nonnegative. The moment condition is vacuous when $h=0$. The sign assumption is used to turn ties into strict splits. It allows an intercept, as well as full-support Gaussian features without one. Examples include fixed multinomial logistic teachers and Gaussian mixtures with distinct means and a common spherical covariance, after rotating the means into a fixed number of coordinates.

Use the same symbol $T$ for the sample matrix with rows $T_i^\top$. We center scores across classes. Write $E=\1^\perp\subset\R^k$, $r=k-1$, and use orthonormal coordinates on $E$. Sample scores are $XQ+TL$ for $Q\in\R^{d\times r}$ and $L\in\R^{h\times r}$. A subscript on a score refers to an original class coordinate. Put
\[
 C_l=\{y\in E:y_l\ge y_j\text{ for all }j\},\qquad
 v_l=e_l-\1/k,\qquad K_l(t)=t v_l+C_l .
\]
A weak separator has every row in $C_l$, allowing zero scores. A strict separator beats every rival strictly on every row. A fit at margin $t$ has every row in $K_l(t)$. These are joint scores as in \citet{crammer}. For the margin problem we charge $\|Q\|_F^2+\|L\|_{\rm pen}^2$. The second term sums the squared entries of $L$ apart from an optional free row multiplying an explicit mark $1$. All coordinates count when discussing divergence of a likelihood fit.

\subsection{A matrix test}

Let $Z\sim\N(0,I_r)$ be independent of $(l,T)$. For $A\succeq0$ and $L$ as above, impose
\begin{equation}\label{eq:ctest}
 \E\dist_P^2(A^{1/2} Z+L^\top T,K_l(t))
             \ \le\ \delta\, P:A
 \qquad (P\succ0,\ \tr P=1).
\end{equation}
Here $P:A=\tr(P^\top A)$, and the squared distance minimizes the quadratic form of $P$ on displacements. Throughout, infima over dimension ratios range over positive reals. Define
\[
 V_\delta=\min_{\eqref{eq:ctest}\ \text{at }t=1}
             \big(\tr A+\|L\|_{\rm pen}^2\big),\qquad
 \delta_{\rm all}=\inf\{\delta:V_\delta<\infty\}.
\]
An empty minimum is infinite. Write $M(R)=\E RR^\top$. We prove that the test is equivalent to a single square-integrable displacement
\begin{equation}\label{eq:classlaw}
 N=A^{1/2}Z,\qquad Y=N+L^\top T+R\in K_l(t)
      \quad\text{a.s.},\qquad M(R)\preceq\delta A .
\end{equation}
Call such a choice a witness. For instance $A=I_r,L=0,Y=v_l$ at $t=1$ gives a witness whenever $\delta\ge2$, by independence and $\|v_l\|<1$. Both $A$ and its rank are variables. The dimension of the test is independent of $n,d$, although optimizing it need not be easy.

At $t=0$ write $\mathcal W_\delta$ for the pairs $(A,L)$ passing the test with $\tr A+\|L\|_F^2=1$, counting the intercept. For distinct labels put
\begin{align*}
 \tau_{ij}&=\inf\{\delta:\exists (A,L)\in\mathcal W_\delta,\
                 (v_i-v_j)^\top A(v_i-v_j)>0\},\\
 \delta_0&=\inf\{\delta:\mathcal W_\delta\ne\varnothing\}.
\end{align*}
For a partition $\pi$, merge its groups into single labels, retaining the marks. Let $d_\pi$ be $\delta_{\rm all}$ computed for this new problem, or zero for one group. A strict separator of $\pi$ uses these merged labels. Its lift repeats each score through its group and subtracts the common mean.

\begin{theorem}[Splits and maximum likelihood]\label{th:classpartition}
The thresholds satisfy
\begin{equation}\label{eq:classhierarchy}
 0<\delta_0=\min_{i\ne j}\tau_{ij},\qquad
 \tau_{ij}=\min_{\pi\ {\rm separating}\ i,j}d_\pi,\qquad
 \max_{i\ne j}\tau_{ij}=\delta_{\rm all}\le1/2 .
\end{equation}
For each $\pi$, strict separation holds with high probability if $\delta>d_\pi$ and fails with high probability if $\delta<d_\pi$, even with coefficients of arbitrary size.

Suppose $\delta$ differs from all $\tau_{ij}$. The pairs with $\tau_{ij}>\delta$, together with the diagonal, form a partition $\pi_*$. With probability tending to one the following hold simultaneously.
\begin{enumerate}
\item In every weak separator, coefficient columns in original class coordinates are identical within each group of $\pi_*$. One weak separator beats all other groups strictly on every row.
\item Each nonsingleton group has a unique finite multinomial maximum likelihood estimate in centered coordinates on its own rows. The infimum of the total negative log likelihood is the sum of the group minima, with singleton cost zero. It is attained exactly when $\pi_*$ has one group.
\end{enumerate}
\end{theorem}

Thus the finest strictly separable partition changes at most $k-1$ times. For the existence of the full estimate alone, it is enough to compare $\delta$ with $\delta_0$. Below it the estimate exists with high probability. Above it a strict split precludes existence even at a later transition. Section~\ref{sec:likelihood} gives the fitted laws and treats the boundary $\delta=\delta_0$.

\lead{A rare third class.}
Take independent labels of probabilities $\epsilon,(1-\epsilon)/2,(1-\epsilon)/2$ and a free intercept as the only mark. To separate the rare class from the others, use $A=1$ and shift the Gaussian toward the common group by $b>0$. Allow the margin to decrease to zero by scaling the parameters. The threshold for this split is at most
\[
       (1-\epsilon)\E(Z-b)_+^2+\epsilon\E(Z+b)_+^2,
                 \qquad Z\sim\N(0,1).
\]
It tends to zero as $\epsilon\downarrow0$, by taking $b$ large first. Full separation requires separating the two common classes even on their own rows, so its threshold is at least $(1-\epsilon)/2$. Indeed for balanced binary labels the scalar test has zero-margin infimum $1/2$ by symmetry and convexity in the shift. Condition on the set of common rows and use their limiting proportion. Thus for small $\epsilon$ the two transitions differ.

\begin{theorem}[Joint hard margin]\label{th:jointmargin}
The least cost of fitting margin one converges in probability to $V_\delta$ in the extended half-line. This value is finite exactly for $\delta>\delta_{\rm all}$. The best nonnegative margin at cost at most $r$ converges to $\sqrt{r/V_\delta}$, taken as zero at infinity.

When finite, the minimum in the test has a unique pair $A,L$. Its displacement $R$ in \eqref{eq:classlaw} at $t=1$ is a unique function of $(N,T,l)$ up to null sets and has $M(R)=\delta A$. Every unit-margin fit of asymptotically optimal cost has noise Gram $Q^\top Q$ tending to $A$ and mark coefficients tending to $L$ in probability. The empirical joint law of its training scores, marks and labels converges in probability in quadratic Wasserstein distance $W_2$ to the law of $(Y,T,l)$. On a fresh row the limiting score is $N+L^\top T$. For an exact minimizer, the fraction of rows with at least one tight comparison tends to
\[
              \PP\{N+L^\top T\notin K_l(1)\}.
\]
\end{theorem}

Here and below, convergence of a fresh law means convergence in probability of the conditional law given the fit and training data. We use the discrete metric on labels. If some classes are missing a free intercept can give an unbounded margin. We take the supremum, allowing infinity on this vanishing event.

\subsection{Context and proof strategy}

\citet{albert} relate finite multinomial estimates to patterns of separation. \citet{deloera} give geometric probability bounds. For binary problems see \citet{candessur,montmargin,lyuclass} on likelihood existence, margins and fitted distributions. For multiclass problems see \citet{loureiro} on Gaussian mixtures and in particular their small-regularization study in Section~3.2, \citet{cornclass} on teacher--student learning and \citet[Chapter~3]{kini} on separation using binary subproblems. A collection of binary fits need not produce common scores with all the required inequalities.

\citet[Proposition~2]{asgari} give a fixed-point criterion for a bounded estimate in a multinomial teacher model with positive definite limiting teacher Gram, and derive detailed laws. Their converse excludes a bounded estimate. Our problem requires distinguishing a diverging estimate from failure of attainment, and finding every group on which a finite fit remains. A related paper \citep{frame} considers independent uniform labels and exactly orthonormal coefficient columns, including negative margins. In the symmetric null case the two normalizations give the same positive-margin curve. The matrix test here allows singular noise covariances and fixed signal coordinates. Our proof is independent of the projection formulas of \citet{frame,full}.

Section~\ref{sec:quadraticcomparison} proves the Gaussian comparison we need. \citet{boschpanahi} study Gaussian min--max problems with repeated features. \citet[Theorems~6.2 and 7.1]{boschcomparison} prove a matrix Gordon inequality on Gram shells and keep an inner Gram choice outside the outer optimization in the general case. Here we compare distances to whole sets of input and output pairs by one interpolation. A common rotation serves all output tests. For the reverse inequality under convexity we explicitly order the two Gram choices.

Section~\ref{sec:bounded} transfers the population constraints to all the training rows and studies uniqueness. Section~\ref{sec:groups} uses a coupling of two population witnesses to join a coarse classifier to a finer one. This lets us rule out separators of unbounded norm without controlling a particular finite-sample choice of scale. Sections~\ref{sec:likelihood} and~\ref{sec:symmetry} treat likelihood and examples.

\section{A matrix Gaussian comparison with a common rotation}\label{sec:quadraticcomparison}

What can be said about a pair $(Q,XQ)$ chosen after observing a Gaussian design $X$? We will replace $XQ$ by independent rows plus a displacement, preserving constraints on all columns and outputs \emph{simultaneously}. The displacement has a prescribed Gram matrix. Its orientation is free.

For rectangular matrices use the pairing $A:B=\tr(A^\top B)$. Throughout this section $d/n\to u^2\in(0,\infty)$ and $s$ is fixed. Take independent standard Gaussian matrices $X,G,H$ of sizes $n$ by $d$, $n$ by $s$ and $d$ by $s$, respectively. Write $\st(n,s)=\{U:U^\top U=I_s\}$, $K_Q=Q^\top Q$ and
\[
                Z(Q,U)=G K_Q^{1/2}-U H^\top Q .
\]

\begin{theorem}[One rotation for every test]\label{th:rotation}
Let $\mathcal Q_n$ be any deterministic nonempty compact set of $d$ by $s$ matrices bounded in Frobenius norm by a constant $C$. Let $f_n(Q,A)$ be continuous on $\mathcal Q_n\times\R^{n\times s}$ and uniformly $C$-Lipschitz in the second argument for normalized Frobenius distance $\|\cdot\|_F/\sqrt n$. Then
\begin{equation}\label{eq:rotate}
 \liminf_n \left\{\E\min_{Q\in\mathcal Q_n} f_n(Q,XQ)
         -\E\min_{Q\in\mathcal Q_n,\, U\in\st(n,s)}
                        f_n(Q,Z(Q,U))\right\}\ \ge\ 0 .
\end{equation}
For compact sets $\Omega_n$ of pairs $(Q,Y)$ with $\|Q\|_F+\|Y\|_F/\sqrt n\le C$, if $\min_{\Omega_n}\|XQ-Y\|_F/\sqrt n\to0$ in probability then
\begin{equation}\label{eq:singlepair}
    \min_{\Omega_n,\,U\in\st(n,s)}
             \|G K_Q^{1/2}-Y-U H^\top Q\|_F/\sqrt n\ \longrightarrow\ 0
                     \quad\text{in probability}.
\end{equation}
In the premise it suffices that each fixed positive tolerance hold with probability at least $e^{-o(n)}$.
\end{theorem}
In particular one may take the maximum over a compact family of Lipschitz tests before minimizing over $Q,U$. All tests see the same $U$. Any compact extra coordinates in the domain are permitted, as the proof projects them out of sublevel sets.

\subsection{A distance with equal gradient Grams}

Define for $A\in\R^{n\times s}$ and $D\in\R^{s\times s}$
\begin{equation}\label{eq:equalgramsenergy}
 e(A,D)=\min_{U\in\st(n,s)}\frac{\|A-UD\|_F^2}{2n}
 =\frac{\|A\|_F^2+\|D\|_F^2-2\|AD^\top\|_*}{2n},
\end{equation}
where $\|\cdot\|_*$ is the nuclear norm. The expression on the right follows by singular value decomposition. At almost every point, putting $V=n\nabla_A e$, $W=n\nabla_D e$, we have
\begin{equation}\label{eq:equalgradient}
       V^\top V=W^\top W,\qquad \nabla^2_{DD}e\preceq I/n
                           \quad\text{(the latter distributionally)}.
\end{equation}
Indeed when $D$ is invertible and $A$ has full column rank the maximizing polar factor of $AD^\top$ is unique and its range is the column space of $A$. Then $V=A-UD$ and $W=-U^\top V$. At fixed $A$, subtracting $\|D\|_F^2/(2n)$ gives a concave function of $D$.

First let $Q^\top Q=K$ be fixed across $\Omega_n$, with $K$ allowed to depend on $n$. We show
\begin{equation}\label{eq:rotatedistance}
  \E\min_{\Omega_n}\frac{\|XQ-Y\|_F^2}{2n}
    \ \ge\ \E\min_{\Omega_n} e(G K^{1/2}-Y,H^\top Q)-o(1).
\end{equation}
Take a $\delta$-net inside $\Omega_n$ in distance $\|\Delta Q\|_F+\|\Delta Y\|_F/\sqrt n$. Its size is at most $(C'/\delta)^{C'n}$ by volume comparison. Both minima change in expectation by $O(\delta)$ by the Gaussian operator norm bounds. At a net point set
\[
       A=\sqrt t\, XQ+\sqrt{1-t}\,G K^{1/2}-Y,\qquad
       D=\sqrt{1-t}\, H^\top Q,\qquad 0\le t\le1 .
\]
Add a common independent Gaussian shift of variance $\tau^2$ per entry to $(A,D)$ to ensure a density even at deficient ranks. The constants below are uniform for $0<\tau\le1$.
Take Gibbs weights proportional to $\exp(-\beta n e(A,D)+\text{tilt})$ and let $F(t)$ be the expected log of the sum of the unnormalized weights divided by $-\beta n$. For two independent draws given the fields put $B=Q_1^\top Q_2$ and write $\Delta V=V_1-V_2$, likewise for $W$. Brackets average over the draws and all randomness. Use the independent positivity tilts of the next paragraph on the $Q$ coordinate. For every $\rho>0$ they give, uniformly in $t$ and the initial weights,
\[
 \PP\{\dist(B,\{B':0\preceq B'\preceq K\})>\rho\}\le\rho .
\]

\lead{Forcing positive overlaps.}
By \citet[Theorem~1 and (1.1)]{positive}, for any $\gamma>0$ a random log tilt on a real unit sphere makes the probability of inner product below $-\gamma$ at most $\gamma$ for two draws from any tilted measure, averaged over the tilt. Conditional on auxiliary coefficients the tilt is a centered Gaussian field with variance bounded in terms of $\gamma$ alone. For a complex unit vector $z\in\mathbb C^s$ and integer $m\ge1$, take the real and imaginary parts of the unit tensor $(Qz)^{\otimes m}/\|Qz\|^m$, using a fixed unit vector at zero. The inner product has numerator $\operatorname{Re}((z^*Bz)^m)$. If every such numerator is nonnegative, $z^*Bz$ is always real nonnegative. Indeed a nonzero argument has a positive multiple with negative cosine, by taking the first absolute multiple exceeding $\pi/2$. Hence $B$ is symmetric positive semidefinite. Also $\operatorname{sym} B\preceq K$ by expanding the Gram of $Q_1-Q_2$.

The closure of the possible pairs $(K,B)$ with distance at least $\rho$ to the matrix interval in the display is compact. The intervals vary continuously, since $[0,K]=K^{1/2}[0,I]K^{1/2}$. Thus finitely many tests suffice, with uniformly negative numerator for at least one test at each such pair. That test has nonzero denominators bounded above uniformly. Choose $\gamma$ smaller than the resulting absolute margins with the number of tests times $\gamma$ at most $\rho$. Add independent log tilts pulled back by these tests. Conditional on all other tilts, the principle applies to the pushforward by the remaining test. A union bound proves the display. The expected maximum absolute total tilt on the net is $O_{\rho,\delta}(\sqrt n)$ by the variance bound. Here $\delta$ in the net argument denotes the mesh only.

\lead{Interpolation derivative.}
The covariance derivatives between states in a common row of $A$ and $D$ are respectively $B-K$ and $-B$. The former vanishes on a single state. On the latter block the single-state Hessian costs at most $s\tr(K)/(2n)$ by~\eqref{eq:equalgradient}. Gaussian differentiation of the weights therefore gives, in integrated form,
\begin{align*}
 F'(t)&\ge -\frac{s\tr K}{2n}
  +\frac{\beta}{2n}\left\langle K:W_1^\top W_1
             -(K-B):V_1^\top V_2-B:W_1^\top W_2\right\rangle\\
 &\ge -\frac{s\tr K}{2n}+
  \frac{\beta}{4n}\left\langle(K-\bar B):\Delta V^\top\Delta V+
                           \bar B:\Delta W^\top\Delta W\right\rangle
           - O(\beta\sqrt\rho).
\end{align*}
For precision first mollify the energy by a smooth compactly supported approximate identity. This preserves the Hessian upper bound. At fixed $n,\tau$ integrate in $t$ and pass to the limit of vanishing mollifier by the density of each shifted state and the linear growth bound on the gradients. This proves the first line. Now replace $B$ by its Frobenius projection $\bar B$ on $[0,K]$, at cost $O(\beta\sqrt\rho)$ by Cauchy--Schwarz and the uniform fourth moments of $\|V\|_F/\sqrt n,\|W\|_F/\sqrt n$ over all states. Swapping the draws transposes $B$ but leaves $\bar B$ unchanged because the interval consists of symmetric matrices. Average the two orders, apply~\eqref{eq:equalgradient} to both draws and expand the squares. This gives the second line, whose bracket is nonnegative.
Integrate, then send $\tau$ to zero. At either endpoint removing the shifts changes the expected value by $O(\tau)$ by the norm bounds. Take $n\to\infty$ first to remove the normalized tilt cost, then $\rho\downarrow0$, $\beta\to\infty$ to remove the entropy error $O(\log(C'/\delta)/\beta)$, and finally $\delta\downarrow0$. At time one the energy is the primary squared distance. At zero it is the auxiliary squared distance. This proves~\eqref{eq:rotatedistance}.

\lead{Variable Gram and nonlinear losses.}
To prove~\eqref{eq:singlepair}, the primary normalized distance concentrates at scale $O(1/\sqrt n)$ by Gaussian Lipschitz concentration, so the exponential-probability hypothesis suffices. Cover the possible Grams by finitely many closed sets of diameter $\epsilon$. For each $n$ choose a nonempty piece of least expected primary distance. This expectation is $o(1)$ at fixed $\epsilon$, by concentration and a union bound. Replace each $Q=V K_Q^{1/2}$ there by $V K^{1/2}$ with one common Gram in the piece, admitting all orthonormal completions $V$ for compactness. This changes the primary and auxiliary distances by $O(\sqrt\epsilon)$ in $L^2$ by the matrix square root bound and the Gaussian norm bounds. Use~\eqref{eq:rotatedistance}, undo the replacement and send $\epsilon$ to zero. This proves~\eqref{eq:singlepair}.

For~\eqref{eq:rotate}, let $a_n$ be the expected primary minimum. Take all pairs with $f_n(Q,Y)\le a_n+\epsilon$ and $\|Y\|_F/\sqrt n\le C'$ for a sufficiently large constant. With high probability $Y=XQ$ at a minimizing $Q$ meets both restrictions by concentration and the operator norm bound. By~\eqref{eq:singlepair} the auxiliary minimum is at most $a_n+\epsilon+o_p(1)$. It too concentrates about its expectation at scale $O(1/\sqrt n)$ since the Gaussian Lipschitz bound is uniform over $Q,U$. Send $\epsilon$ to zero. This proves Theorem~\ref{th:rotation}.\fin

\subsection{Two-sided comparison for convex problems}\label{sec:convexmatrix}

Write $A_Q=(Q^\top Q)^{1/2}$ and $D_B=(B^\top B)^{1/2}$. Let $Q,B$ run over nonempty compact subsets of $\R^{d\times s},\R^{n\times s}$ of bounded Frobenius norm as above. Allow an arbitrary continuous offset $c(Q,B)$. Either variable may carry additional coordinates in a compact space on which the offset and the domains can depend. For a payoff $F$ write $p(F)=\min_Q\max_B F$ and $q(F)=\max_B\min_Q F$. Consider
\begin{align*}
 F_X&=c+B:XQ/\sqrt n,\\
 F_-&=c+(B:G A_Q-\|B Q^\top H\|_*)/\sqrt n,\\
 F_+&=c+(Q:H D_B+\|Q B^\top G\|_*)/\sqrt n .
\end{align*}
In particular the two nuclear norms depend on the \emph{relative} positions of the columns. A sum of columnwise scalar comparisons would miss this dependence.

\begin{theorem}[A matrix Gaussian min--max theorem]\label{th:cgmt}
Up to errors tending to zero in mean,
\begin{equation}\label{eq:sandwich}
             p(F_X)\ \ge\ p(F_-)\ \ge\ q(F_+)\ \ge\ q(F_X).
\end{equation}
More precisely, the negative part of each successive difference tends to zero in $L^1$. The common-rotation lower bound lies between the first two terms in the same sense. If the expected minimax gap of $F_X$ tends to zero, all these values agree up to $o_{L^1}(1)$. This holds in particular for compact convex domains and convex--concave $c$ with linear extraction of $Q,B$ from the full variables.

For the middle bounds one can also use the ordinary payoff
\[
                  F_0=c+(B:G A_Q+Q:H D_B)/\sqrt n
\]
with \emph{both} Grams restricted before optimization as described in the proof.
\end{theorem}

\begin{proof}
All the values concentrate in $L^1$ at scale $O(1/\sqrt n)$ by Gaussian concentration. Theorem~\ref{th:rotation} and the nuclear relaxation give the first inequality. Extra coordinates cost nothing in that theorem. In the sublevel-set proof one projects them out of the compact set of pairs. Apply the same inequality to the negative transposed problem to obtain the last inequality, changing Gaussian signs by symmetry. The normalizing factor $\sqrt{d/n}$ is bounded above and below.

For the middle comparison cover the possible $A_Q,D_B$ by finitely many closed cells of diameter $\eta$, independent of dimension. Ignore empty restrictions. Let $p_{ij},q_{ij}$ be the expected values of $p(F_0),q(F_0)$ restricted to cells $i,j$, respectively. On any fixed pair of cells,
\[
 \E\,p_{i,j}(F_-)=p_{ij}+O(\eta)+o_n(1),
 \qquad \E\,q_{i,j}(F_+)=q_{ij}+O(\eta)+o_n(1),
\]
where on the left the subscripts indicate domain restrictions. Indeed the negative nuclear term before normalization is the minimum of $Q:H O D_B$ over orthogonal $O$. Replacing $D_B$ by a constant representative changes the normalized payoff uniformly by $O(\eta)$ in mean. The rotation minimum can now be taken outside both optimizations. Restore $D_B$. Each fixed rotation has the same expected value, and the additional optimization changes it by $o_n(1)$ by concentration and finite nets in $\mathrm O(s)$, since the expected Lipschitz constant in $O$ is bounded. The positive nuclear term works identically with a maximum.

Moving the choice of the second cell outside the first player's optimization within a cell, we obtain, up to $O(\eta)+o_n(1)$,
\[
 \E p(F_-)\ \ge\ \min_i\max_j p_{ij}\
       \ge\ \max_j\min_i q_{ij}\ \ge\ \E q(F_+).
\]
In the outer inequalities we used concentration on the finitely many cells. The middle inequality uses only weak duality twice. Let $\eta\downarrow0$. In particular for a vanishing primary gap the restricted Gaussian game has a saddle in its two Gram choices up to vanishing errors, even though its individual cells need not be convex.
\end{proof}

\begin{corollary}[Convex losses]\label{cor:convexrotate}
If the domain of $Q$ in Theorem~\ref{th:rotation} is convex and $f_n(Q,Y)$ is jointly convex, then the difference in~\eqref{eq:rotate} tends to zero, also in $L^1$ before expectation. Extra coordinates in a compact convex domain are allowed. There is no separability assumption.
\end{corollary}
\begin{proof}
Introduce a variable $Y$ on the minimizing side with $\|Y\|_F\le C'\sqrt n$ and a maximizing $B$ of Frobenius norm at most the Lipschitz constant of $f_n$ in the normalized second argument. Take $c=f_n(Q,Y)-B:Y/\sqrt n$. Maximizing over $B$ adds the Lipschitz penalty for replacing the primary or rotated output by $Y$. On both sides the cap is inactive for large enough fixed $C'$ with high probability by the Gaussian norm bounds. The expected errors tend to zero by testing $Y=0$ outside this event and using the same Lipschitz bound. Apply Theorem~\ref{th:cgmt} to the primary and common-rotation values.
\end{proof}

\section{From a matrix budget to an exact fit}\label{sec:bounded}
\subsection{Closedness and the population test}

Fix $A,L$ and a margin $t$. In the finite-dimensional space of symmetric matrices take
\[
 \{B:B\succeq M(R)\text{ for some }R\in L^2(N,T,l),\
              N+L^\top T+R\in K_l(t)\ \text{a.s.}\}.
\]
This is nonempty by using $t v_l$ as target. Conditional averaging removes any extra randomness, by convexity of the target set and the squared projection in every direction. The set is convex by averaging displacements. It is closed by weak compactness on bounded balls in $L^2$, weak closedness of a closed convex constraint, and lower semicontinuity of the squared norm in each direction.

If $\delta A$ is outside, a strictly separating linear functional has positive semidefinite matrix since the set is upper closed. Adding a small positive multiple of $I$ preserves strict separation because every moment is positive semidefinite. At this positive price the infimum equals the expected squared distance by pointwise projection. Projection is continuous for each label and the displacement has finite second moment by comparison with $t v_l$. Normalize the price by its trace. This proves equivalence of \eqref{eq:ctest} and \eqref{eq:classlaw}, including singular $A$.

Allowing $A,L$ to vary over bounded sets, the same compactness argument works with $A^{1/2}Z$ on a fixed probability space. All witnesses have bounded displacement second moment there. For unit margins, bounded cost bounds even a free intercept. Average the pairwise constraints on the rows of first one label and then the other, using positive proportions, Cauchy--Schwarz and the moment bounds. These inequalities bound every intercept difference, hence the centered intercept. This proves attainment of any finite $V_\delta$. It also shows $V_\delta>0$, since cost zero leaves only constant scores and every label occurs.

\subsection{A transfer in both directions}

\lead{Necessity on a coefficient ball.}
Here is a useful form of the transfer. Consider fits with $\|Q\|_F+\|L\|_F\le C$. When testing events of probability bounded away from zero along a subsequence, we may pass to a further subsequence and obtain $A,L$ as limits of the noise Gram and mark map and a weak limit of the empirical score, mark and label laws. This limit admits
\begin{equation}\label{eq:budget}
        Y=N+L^\top T+R,\qquad N\sim\N(0,A)
              \text{ independent of }(T,l),\qquad M(R)\preceq\delta A .
\end{equation}
The displacement may carry extra randomness. If its budget is saturated the convergence in this extraction is in $W_2$. We specify the extraction so it also applies to exceptions defined by a failure of $W_2$ convergence.

Keep any deterministic closed restrictions on $(Q,L,Y_n)$ given the sample marks and labels, where $Y_n$ denotes the proposed $n$ training scores. Cap $\|Y_n\|_F/\sqrt n$ at a large constant, losing vanishing probability for actual fits by the operator norm bound and empirical second moments. The closed restrictions may for example impose membership in row sets, an objective upper bound, or distance at least $\epsilon$ from a specified law in $W_2$. Suppose these restrictions are met by some fit with probability bounded below. Condition on a deterministic sequence of mark and label arrays converging in $W_2$ to their law for which conditional probability stays bounded below. Such a choice exists by the empirical law of large numbers and averaging. Project the compact proposed triples to pairs $(Q,Y_n-TL)$ and apply \eqref{eq:singlepair}. With high auxiliary probability we can keep all restrictions and obtain
\[
   Y_n=G A_n^{1/2}+TL_n+D_n+o_F(\sqrt n),\qquad
   A_n=Q_n^\top Q_n,\qquad D_n=-U H^\top Q_n,
\]
where the error is measured in Frobenius norm. Uniformly $D_n^\top D_n/n\preceq(\delta+o(1))A_n$ on typical events, by the law of large numbers for $H^\top H/n$. The rows of $G$ jointly with the fixed marks and labels converge empirically in $W_2$ to the product law in probability, by conditioning for bounded tests and convergence of second moments.

Choose typical realizations, extract parameters by compactness and take joint weak row limits by bounded second moments. Lower semicontinuity in each direction gives \eqref{eq:budget}. At saturation the upper bound also gives convergence of the displacement second moments. Joint $W_2$ convergence follows, so a closed $W_2$ discrepancy persists. The transfer does not assert that an arbitrary selection rule on the primary sample couples to the auxiliary one.

In particular every limiting parameter pair from fits at fixed margin, even with root mean square violation tending to zero, must pass \eqref{eq:ctest}. Otherwise use the closed restriction that the parameters stay at a fixed positive distance from the feasible set, and a vanishing deterministic tolerance on root mean square violation along a subsequence. The weak limit meets the row constraints by lower semicontinuity. On bounded-cost margin fits the preceding intercept argument also works empirically on typical samples, using $\|X\|_{\op}/\sqrt n=O(1)$ and positive label fractions.

\lead{Sufficiency for convex losses.}
Take any joint law satisfying \eqref{eq:budget}. With $L$ fixed and $Q^\top Q\preceq A$, the minimum root mean square distance to the row targets tends to zero in probability if $Y$ meets them. For an average convex Lipschitz row loss depending on the label, the minimum is at most the population value plus $o_p(1)$. Both objectives have bounded Lipschitz constants for the normalized output norm. The Gram inequality gives a convex domain since it means $\|Qx\|^2\le x^\top A x$ for every $x$. Apply Corollary~\ref{cor:convexrotate} conditionally on the labels and marks. The comparison errors are uniform for bounded Lipschitz and domain constants, since the comparison holds along every deterministic sequence. Both minima concentrate conditionally.

For the auxiliary problem take i.i.d.\ rows from the given law, realizing $N$ as $A^{1/2}Z$ by conditional sampling, with rows of $G$ equal to $Z^\top$. Take $H$ independent. The array $D$ of displacements has $D^\top D/n\to M(R)$. Set $\lambda=\lambda_{\min}(H^\top H/n)\to\delta$. Change $D$ by $o_p(\sqrt n)$ in Frobenius norm to obtain $D'^\top D'\preceq n\lambda A$. Indeed write $D/\sqrt n$ as a frame times its Gram square root, then replace the root by $\min(1,\sqrt{\lambda/\delta})M(R)^{1/2}$. Put $W=(D'^\top D')^{1/2}$, choose a frame $U$ with $-UW=D'$, and take
\[
                   Q_0=H(H^\top H)^{-1}W .
\]
Almost surely for large $n$, $H^\top Q_0=W$. Since $(H^\top H)^{-1}\preceq I/(n\lambda)$, we have
\[
 Q_0^\top Q_0=W(H^\top H)^{-1}W\preceq W^2/(n\lambda)\preceq A .
\]
Append a component in the orthogonal complement of the columns of $H$ with Gram $A-Q_0^\top Q_0$ by multiplying an orthonormal frame there by the positive semidefinite square root of the deficit. This is possible for $d\ge2r$ even if $A$ is singular. This realizes the desired auxiliary scores to vanishing root mean square error. The ordinary law of large numbers and the comparison finish the proof.

\subsection{Repairing every row}

\begin{lemma}[Correcting small errors]\label{le:correctmargin}
For a standard Gaussian block $B$ of $p$ columns with $p/n$ tending to a positive constant, with high probability every $e\in\R^n$ can be written $e=Bw+z$ with
\[
               \|w\|+\|z\|_\infty\le C\|e\|/\sqrt n .
\]
\end{lemma}
\begin{proof}
With high probability $\|B^\top x\|\ge c\sqrt n\|x\|$ on every coordinate subspace of dimension at most $\xi n$, by a sphere net, Gaussian tails and a union bound for sufficiently small fixed $\xi$. Also $\|B\|_{\op}\le C\sqrt n$. If $\|x\|_1<b\sqrt n\|x\|$, retaining the largest $\lfloor\xi n\rfloor$ entries loses Euclidean norm at most $2b\|x\|/\sqrt\xi$. Thus for small $b$ the restricted bound extends up to a constant to these vectors. Consequently
\[
                \|B^\top x\|+\|x\|_1\ge c'\sqrt n\|x\|
\]
uniformly. Compare support functions of the sum of the image of the Euclidean unit ball and the unit cube with the Euclidean ball of radius $c'\sqrt n$. The sum contains the ball. Scaling both summands by $\|e\|/(c'\sqrt n)$ proves the assertion with $C=2/c'$.
\end{proof}

\lead{Exact sufficiency at the same ratio.}
Scale the witness by $1+\epsilon$ to create a uniform interior margin. Writing $R$ for the original displacement, shrink the scaled residual on each row by a factor $1-\min(1/2,\epsilon/(4(1+\epsilon)\|R\|))$, taking the shrinkage as $1/2$ at zero. The modified row still has margin at least $1+\epsilon/2$. Its displacement moment divided by $(1+\epsilon)^2$ is strictly below $\delta A$ on the range of $A$. Indeed in a direction of equality with positive budget the shrinkage removes positive second moment. The null space costs nothing. So the preceding construction works at a slightly smaller ratio. Use the spare columns and Lemma~\ref{le:correctmargin} columnwise to correct to uniform $o_p(1)$ error at coefficient cost $o_p(1)$. The fit is now exact. The resulting change in root mean square training norm from correction is also $o_p(1)$. Letting $\epsilon\downarrow0$ slowly gives the desired norm. This proves convergence of the optimal value, also at infinity by necessity for every bounded cost. It also proves that $V_\delta<\infty$ implies $\delta>\delta_{\rm all}$. This last conclusion is about the limiting test.

The margin conversion in Theorem~\ref{th:jointmargin} now follows by homogeneity. Strict separation below the threshold will be treated in Section~\ref{sec:groups}.
\subsection{Identifying the optimal classifier}\label{sec:pinclassifier}

\lead{A covariance coupling.}
Write $N=A^{1/2}Z$. Take two laws as in~\eqref{eq:budget} for the same row law $(T,l)$, both feasible at the same ratio $\delta$. The parameters and margin requirements may differ. They admit a coupling with a common $(T,l)$, a jointly Gaussian pair of noises independent of $(T,l)$, and
\begin{equation}\label{eq:classcouple}
                    \E R_1 R_2^\top=\delta\,\E N_1N_2^\top .
\end{equation}
Indeed take any cross covariance $C$ making the block covariance with diagonals $A_1,A_2$ positive semidefinite. Draw the Gaussian pair $(N_1,N_2)$ and, independently of the pair, a single $(T,l)$. Conditional on $(N_1,N_2,T,l)$ draw $R_1,R_2$ independently, each from its own kernel given $(N_i,T,l)$. Map $C$ to $\delta^{-1}\E R_1R_2^\top$. This stays in the same compact convex set by the joint second moment bound with nonnegative diagonal deficits. The map is continuous. Approximate the two conditional means in marginal $L^2$ by bounded continuous functions. Cauchy--Schwarz controls the error uniformly, and Gaussian weak continuity handles the approximations even at singular covariances. Apply Brouwer's theorem in the affine hull.

Every linear combination now satisfies the budget with its own combined noise covariance. In particular the set of upper bounds $(B,L)$ admitting a fit with some $A\preceq B$ is convex, even jointly in the required margins. The cost of the midpoint of two optimal fits is the original minimum minus
\[
      \tfrac14\big(\E\|N_1-N_2\|^2+\|L_1-L_2\|_{\rm pen}^2\big).
\]
Thus the paid parameters agree and $N_1=N_2$ almost surely. Equation~\eqref{eq:classcouple} and the two moment bounds imply $M(R_1-R_2)=0$ and $M(R_i)=\delta A$. This applies also when coupling a witness to itself. Since the two conditional draws in this case are independent and equal almost surely, the residual is a function of $(N,T,l)$ up to null sets. This argument proves uniqueness and saturation even for singular $A$, apart from a possible free intercept.

\lead{Uniqueness of a free intercept.}
If two optimal intercepts differ, group labels by equal coordinates of the difference. Their midpoint with the common noise and residual has an extra fixed margin $c>0$ on all cross-group comparisons. Let $v(s)$ be the minimum population cost with unit margins within groups and margin $s$ across groups. It is nondecreasing and convex by the coupling. Since $v(1+c)=v(1)$, it is constant on $(-\infty,1]$.

For a group $g$ of probability $p_g$, let $v_g$ be its own conditional minimum at ratio $\delta/p_g$, zero for a singleton. Restricting and centering scores within $g$ gives a feasible conditional witness. Indeed the conditional moment of the projected residual is at most $\delta/p_g$ times the projected noise covariance. Thus $v(s)\ge\sum_g v_g$. Conversely concatenate optimal group witnesses with independent noises, using each residual only on that group's own rows. This meets the full budget and all within-group margins. To see that the cost is approached as $s\to-\infty$, scale by $1+\epsilon$ and shrink residuals as above, giving margin at least $1+\epsilon/2$ within groups and budget $(\delta-\eta)A$ for some $\eta>0$ in the scaled variables. Add independent noise $aZ'$ of covariance $a^2 I$ and correct deficits by $D=bv_l$, where $b$ is the largest positive deficit over the requested comparisons, or zero. The within-group contribution to $\E b^2$ is at most $\E(\sqrt2a\|Z'\|-\epsilon/2)_+^2=o(a^2)$. For each $a$, the cross-group contribution tends to zero as $s\to-\infty$ by square integrability. Choose $t>0$ with $(1+t)(\delta-\eta)<\delta$, then $a$ small and $s$ sufficiently negative. This gives
\[
  M(R+D)\preceq (1+t)M(R)+(1+1/t)\E b^2 I
                   \preceq \delta(A+a^2 I).
\]
Send $a,\epsilon$ to zero in that order. Hence $v(1)=\sum_g v_g$.

At a full optimum the paid components constant within groups must therefore vanish, and each centered conditional witness is optimal. By conditional saturation the residual component of a group must vanish off that group, since its own rows exhaust its budget. Full saturation then makes all cross-group noise covariances zero. The Gaussian blocks are independent. Each conditional residual depends only on its own Gaussian block and the marks and label, by conditional determinism proved above. There must be a nonsingleton group since otherwise the full paid cost is zero. Such a group has nonzero noise covariance by~\eqref{eq:overlapclass}. A coordinate of positive variance in that group therefore gives on another group's rows an unbounded Gaussian fluctuation independent of the true group's score given the marks and label. Fixed intercepts cannot protect the cross-group inequality. This contradiction proves uniqueness.

\lead{Transfer of the training law.}
Apply~\eqref{eq:singlepair} to compact sets of proposed exceptions with bounded weights, cost tending to the optimum, and bounded root mean square scores in the target sets, with a fixed parameter or $W_2$ discrepancy. Use pairs $(Q,Y_{\rm sample}-T L)$ for candidate training scores $Y_{\rm sample}$. On the auxiliary side take the weak limit as in necessity. Its displacement has moment at most $\delta A$, hence exactly this moment by saturation. There is no escaping second moment, by the upper bound on the prelimit Grams. The Gaussian and mark terms converge in $W_2$ as well. Uniqueness contradicts the proposed exceptional set. Fresh score convergence follows by conditioning on the fitted coefficients.

\lead{Support vectors.}
Every pairwise noise contrast has positive limiting variance, since otherwise the corresponding contrast of $R$ is zero and the two labels cannot both meet their margins given the marks. Fresh gaps therefore have no atoms. Deleting one or two specified rows preserves all the limits just proved. Choose fits measurably using just the retained sample, for example using the shortest intercept among optima. All optimal paid variables for nested deletions are $o_p(1)$ apart by projection of zero on nested convex feasible sets of paid coefficients, using convergence of the norms. Intercepts also converge to the same limit. On its own missing row the score of a single-deletion fit differs by $o_p(1)$ from that of a double-deletion fit by independence. A row is active precisely when the deleted fit fails it, up to events of probability tending to zero. Indeed a deleted fit passing strictly is optimal also with the row included, while a full optimum with the row slack must solve the deleted problem by moving a short distance toward any better deleted fit. All deleted optima have the same paid variables, and their intercept diameter vanishes, so the atomless limit removes the ambiguity. Two such tests using the double deletion are conditionally independent with convergent probabilities. A first and second moment argument proves the support assertion. These arguments hold for a uniformly chosen row or pair independently of the data, including arbitrary choices among finite-sample optimal intercepts.

\section{Which pairs can split?}\label{sec:groups}

A strict fit on a finite sample can be rescaled to unit margin, but its cost might explode. To address this possibility we first prove two population statements. All conditional label problems inherit the hypotheses. Indeed for any nonempty group $g$ the law of $T$ given $l\in g$ is equivalent to its original law by \eqref{eq:overlapclass}, with density bounded by $1/p_g$ for $p_g=\PP(l\in g)$. The sign condition and positive definiteness persist. When conditioning on a group we keep just its label set, whereas when merging we keep all rows.

\subsection{Keeping a specified pair apart}

\begin{lemma}\label{le:pair}
Suppose $(A,L)\in\mathcal W_\delta$ and a pair $i,j$ has positive noise contrast variance. Then there is a partition $\pi$ separating $i,j$ with $d_\pi\le\delta$.
\end{lemma}
\begin{proof}
Use an associated weak witness and put
\[
 a_h=A^{1/2}v_h,\qquad m_h=(L^\top T)_h,\qquad
 D=(A^{1/2})^\dagger R ,
\]
where the dagger denotes the Moore--Penrose inverse. As $R$ lies in the range of $A$ almost surely, each score equals $a_h^\top(Z+D)+m_h$ and $M(D)\preceq\delta I$. Our two specified points differ. Equal points have equal mark scores almost surely, since either label can win at almost every $T$.

We shall retain a subset of these points and modify $D$ by $O(\eta)$ in norm. After subtracting common scores and taking contrast coordinates, scores of the form $B^\top(Z+D')+m'$ with centered point matrix $B$ give a witness for the new labels. The Gram is $B^\top B$ and $M(B^\top D')\preceq(\delta+O(\eta)) B^\top B$ by Cauchy--Schwarz. The noise is still independent of the marks and coarsened label. Extra Gaussian coordinates and fine labels may be integrated out by conditional averaging of the displacement.

If a constant is available, group identical points and keep one representative of each. On a row with true point $a_h$ add $2\eta a_h$ to $D$, and subtract $\eta\|a_s\|^2$ from each mark score $m_s$. Every gap to another point increases by $\eta\|a_h-a_s\|^2$.

Otherwise retain just the distinct vertices of the convex hull. Write each point $a_h$ as a fixed convex combination of those vertices, with weights $w_{hs}$. When $h$ wins we have $m_h\ge\sum_s w_{hs}m_s$. The inequality must hold for almost every $T$ since $h$ has positive conditional probability. The sign assumption forces equality. Thus on its rows each vertex with positive weight also wins. Assign $h$ to any such vertex. We can choose different vertices for $i$ and $j$, since the only obstruction would be two identical singleton supports. Every retained vertex represents itself. For each assigned true vertex add to $D$ a fixed strictly exposing vector for that vertex times $\eta$.

In both cases finiteness gives a uniformly positive margin for every fixed $\eta>0$. Rescale the scores to unit margin and let $\eta$ decrease to zero.
\end{proof}

Any normalized weak witness has $A\ne0$. Otherwise the displacement vanishes and all mark scores must agree by overlap, contrary to normalization and positive definiteness. Thus some pair has positive contrast. Conversely a unit-margin witness for a merged problem repeats to a weak witness on the original labels. Repetition and centering are linear transformations of scores, preserving the budget by congruence. Renormalize the coefficients, counting every mark. Any two groups have positive contrast variance by the same two-label argument as for support vectors. This proves
\[
                \tau_{ij}=\min_{\pi\ {\rm separating}\ i,j} d_\pi,
        \qquad \delta_0=\min_{i\ne j}\tau_{ij}.
\]
These minima are finite. Any binary split has threshold at most $1/2$ by setting the mark map to zero and projecting a scalar Gaussian onto the required half-line at margin tending to zero. Compactness at normalization one gives a weak witness at $\delta_0$. At ratio zero the displacement would vanish. Since $N$ is independent of the label given the marks, the scores would tie almost surely, contradicting normalization. Hence $\delta_0>0$.

Two unit-margin witnesses for partitions at a common ratio yield one for their common refinement. Repeat and center each in the refined coordinates, couple by \eqref{eq:classcouple} with the same refined label and marks, and add. Each required gap has at least one contribution of one or more, and the other is nonnegative. Repeating gives
\[
                     \delta_{\rm all}=\max_{i\ne j}\tau_{ij}\le1/2
\]
by working at any ratio above the maximum. For a ratio avoiding all $\tau_{ij}$, let $\pi_*$ be the common refinement of the partitions with $d_\pi<\delta$. It distinguishes precisely the pairs with $\tau_{ij}<\delta$. Its own threshold is below $\delta$, since finitely many witnesses can be taken at a common smaller ratio. For one group we use the zero score.

\subsection{Extending a conditional split}

\begin{lemma}\label{le:refine}
Let $g$ be a nonsingleton group of a partition $\pi$ with $d_\pi\le\delta$. Suppose the conditional problem on $g$ has a strict split into subgroups with threshold at most $\delta/p_g$. Then the refined partition $\pi'$ has $d_{\pi'}\le\delta$.
\end{lemma}

\begin{proof}
Choose $\delta<\lambda<\mu$. Take a unit-margin witness for $\pi$ at ratio $\lambda$, repeated and centered on $\pi'$. Take a witness of margin two for the split of $g$ at ratio $\lambda/p_g$. Embed the latter scores on the new subgroups with zero coordinates on the other groups. Use a Gaussian of the same covariance independent of the whole refined label and marks. Given a true label in $g$, sample the displacement by its conditional kernel given this Gaussian, the marks and the refined label. On the other rows take displacement zero, keeping the Gaussian and mark terms. Thus the unconditional displacement moment is multiplied by $p_g$ and the budget holds at $\lambda$.

Couple the witnesses at ratio $\lambda$ by \eqref{eq:classcouple}, with one common refined label and mark vector. Add the second score $Y_2$ to $m$ times the first, $m>2$. Let $A_m,R_m$ denote the resulting noise covariance and displacement. The budget is $M(R_m)\preceq\lambda A_m$. Within $g$ the margin is two. Against any other coarse group it is at least $m-\sqrt2\|Y_2\|$.

Add an independent $aZ'$ of covariance $a^2 I$ in the refined contrast space and correct each row by $b v_l$, using its refined label and its largest positive deficit $b$ at margin one, or zero if none. We have
\[
 b^2\le(\sqrt2 a\|Z'\|-1)_+^2+
          (1+\sqrt2\|Y_2\|+\sqrt2a\|Z'\|-m)_+^2 .
\]
The first expectation is $o(a^2)$ as $a\downarrow0$. For fixed $a$ the second tends to zero as $m\to\infty$ by square integrability. Choose $s>0$ with $(1+s)\lambda<\mu$, then $a$ small and $m$ large, giving
\[
 M(R_m+bv_l)
   \preceq(1+s)\lambda A_m+(1+1/s)\E b^2 I
   \preceq\mu(A_m+a^2 I).
\]
This gives a bounded witness at the larger ratio, with no uniform bound on its size required as $\mu\downarrow\delta$.
\end{proof}

\subsection{From the tests to the sample}

At a ratio avoiding all pair thresholds, each nonsingleton group of $\pi_*$ is strictly below its conditional $\delta_0$ at ratio $\delta/p_g$. Otherwise the preceding lemma would split some tied pair at threshold at most $\delta$. On such a group's rows there is with high probability no nonzero weak separator in centered coordinates. Indeed a nonvanishing chance of one would, after normalization of the full coefficient norm to one, give a population weak witness by Section~\ref{sec:bounded}. The number of group rows divided by $n$ converges to $p_g$. Conditional on this count, those rows are i.i.d.\ from the conditional law. A failure with nonvanishing probability therefore gives a subsequence of typical deterministic counts with that same property.

The population fit for $\pi_*$ gives a strict sample fit with high probability by Section~\ref{sec:bounded}. Every sample weak separator, restricted and centered within a group, is a weak separator on those rows. Hence every such restriction is zero in coefficient space. This proves the asserted ties. In particular for $\delta<\delta_{\rm all}$ some group has at least two labels and strict separation fails. If $\delta$ is itself a pair threshold below $\delta_{\rm all}$, append independent Gaussian columns to reach a slightly larger ratio still below $\delta_{\rm all}$ avoiding all pair thresholds. A strict fit would survive this enlargement. Applying this argument to every merged problem yields the claim for all $d_\pi$. The one-group problem is vacuous. Below the first split, the single group lacks all nonzero weak separators with high probability. Above it, a fixed partition with smaller threshold is strictly separable with high probability, regardless of other equalities.

Within a nonsingleton group, absence of a nonzero weak separator implies coercivity of the logistic loss by compactness of the unit coefficient sphere. In each direction some competitor strictly beats the true label, and the maximum such defeat has a positive minimum on that sphere. It also implies injectivity of the score map, hence strict convexity in centered coefficients. The full loss is bounded below by the sum of the within-group losses by dropping the other groups from each denominator. Appending a diverging multiple of the strictly separating group scores to the within-group fits attains this lower bound in the limit. With more than one group all omitted exponentials are strictly positive at every finite coefficient vector. This proves Theorem~\ref{th:classpartition}.\fin

\section{The fitted multinomial probabilities}\label{sec:likelihood}

Write $\ell_l(y)=\log\sum_i\exp(y_i)-y_l$ in original class coordinates on $E$. Here we use average loss over rows, with no penalty.

\begin{theorem}[Likelihood and divergence at the first split]\label{th:likelihood}
For $0<\delta<\delta_0$ there is exactly one triple $A,L,P$ with $A,P\succ0$ solving the following system. The matrix $P$ here has no trace constraint. Take $N\sim\N(0,A)$ independent of the marks and label, and put
\begin{gather}
  R=\arg\min_x\{\ell_l(N+L^\top T+x)+x^\top P x/2\},
                   \qquad Y=N+L^\top T+R ,\nonumber\\
  M(R)=\delta A,\qquad
  \E R N^\top=-\delta A,\qquad \E T R^\top=0 .\label{eq:logistic}
\end{gather}
The minimum loss tends in probability to $J_\delta=\E\ell_l(Y)$. Every fit within $o_p(1)$ of the infimum has limiting noise Gram $A$, mark coefficients $L$, empirical marked score law $(Y,T,l)$ in $W_2$, and fresh scores distributed in the limit as $N+L^\top T$.

At every $\delta\ge\delta_0$, \emph{including equality}, there is no such triple and the coefficient norm of every $o_p(1)$-optimal fit diverges in probability. This does not settle the probability of exact finite attainment at the transition.
\end{theorem}
\begin{proof}
Minimize $\E\ell_l(N+L^\top T+R)$ over $M(R)\preceq\delta A$. On any closed ball $\tr A+\|L\|_F^2\le C^2$ this infimum is attained by tightness and lower semicontinuity. The sample infimum on the corresponding ball converges to it. Indeed the lower comparison is just the compact necessity argument with mean loss as the Lipschitz objective. Conversely use Corollary~\ref{cor:convexrotate} at fixed $L$ with $Q^\top Q\preceq A$ and the auxiliary construction for~\eqref{eq:classlaw}. No uniform correction is needed for average loss.

Below $\delta_0$ consider $h_l(y)=\max_j(y_j-y_l)$, which is nonnegative, homogeneous and bounded by $\ell_l$. On the coefficient sphere of radius one its population infimum is positive by compactness and the definition of $\mathcal W_\delta$. The same bound up to a factor of two holds with high probability on the sample sphere by the lower comparison alone. This proves uniform coercivity and reduces both problems to bounded coefficients.

Couple any two population optima with a common $(T,l)$ by~\eqref{eq:classcouple}. Strict convexity on the contrast space forces $Y_1=Y_2$. But
\[
 \delta\E\|N_1-N_2\|^2\ \ge\ \E\|R_1-R_2\|^2
       =\E\|N_1-N_2\|^2+\E\|(L_1-L_2)^\top T\|^2 .
\]
Since $\delta<1$ this forces equality of parameters and residuals. The self-coupling gives saturation and conditional determinism as before. The same compact exceptional-set argument as in Section~\ref{sec:pinclassifier} transfers the unique law to every sequence of near minimizers. For $\delta\ge\delta_0$ use a normalized weak witness at $\delta_0$. Its scores cannot vanish identically. Otherwise
\[
 \delta_0\tr A\ge \E\|R\|^2
 = \tr A+\E\|L^\top T\|^2,
\]
contrary to $\delta_0<1$ and normalization. Couple it to any finite candidate at the current ratio. Adding the weak scores strictly decreases expected loss, since with positive probability at least one true-versus-competitor gap increases strictly. Thus every fixed bounded ball has a positive population gap to some larger ball. The bounded comparisons prove the divergence assertion.

It remains to establish the equations. Put $G=\nabla\ell_l(Y)$ at a population optimum. For any scalar random variable $f$ on the same probability space with $\E f R=0$ and $\E f^2\le\delta$, and any fixed $v$, replace $N$ by $N+tvg$ for a fresh scalar standard normal $g$, and $R$ by $R+tvf$. The noise covariance increases by $t^2vv^\top$ and the displacement moment by $t^2(\E f^2)vv^\top$, so the budget holds for both signs. Extra randomness is allowed in \eqref{eq:budget}. Since the gradient is bounded and $g$ has mean zero independently of the original variables, differentiation gives $\E f G=0$. Rescaling shows that all gradient coordinates belong to the $L^2$ span of the residual coordinates. The moment of $G$ is positive definite on $E$. Indeed for any nonzero contrast choose a label attaining its largest coordinate. On that event the inner product of the contrast with $G$ is strictly negative since every softmax weight is positive. Hence $M(R)$ and $A$ are positive definite.

For fixed $A,L$ the displacement optimization is convex with strict feasibility at zero. Separating the upper epigraph in moment and loss gives a positive semidefinite multiplier $P/2$ and $G+PR=0$. Indeed the set of upper bounds on $M(R)$ and expected loss is convex and closed as in Section~\ref{sec:bounded}. Support this set at the optimal point, where the budget is saturated. Both multiplier components are nonnegative in their respective orders. Strict feasibility rules out a zero loss component. Otherwise the nonzero positive semidefinite moment multiplier would have strictly smaller pairing at $R=0$ than at $\delta A$. Setting it to one, differentiation in every $L^2$ direction gives the displayed stationarity condition. Full rank of $M(G)$ gives $P\succ0$, and full rank of $M(R)$ gives uniqueness. Variations of $L$ give $\E T G^\top=0$. Simultaneously transforming $N,R$ by $I+tB$ for arbitrary $B$ gives $\E G(N+R)^\top=0$. This proves~\eqref{eq:logistic}.

Conversely couple any solution with an arbitrary competitor using~\eqref{eq:classcouple} and write $C=\E N N'^\top$. The proximal minimizer is a function of $N,T,l$ and is bounded by the gradient equation $PR=-\nabla\ell_l(Y)$. The marks and label are independent of the joint noise pair, so Gaussian regression gives
\[
       \E R N'^\top=\E R N^\top A^{-1}C=-\delta C=-\E R R'^\top .
\]
Together with the mark equation this gives $\E R(Y'-Y)^\top=0$. Thus $\E G^\top(Y'-Y)=0$ and convexity proves optimality. This proves uniqueness and excludes a solution at or above the first split.
\end{proof}

For any ratio avoiding the pair thresholds, each nonsingleton group $g$ of the finest partition is strictly below its own first split at ratio $\delta/p_g$, by the same refinement argument. Compute $J^{(g)}$ using its conditional data law. The full infimum tends to $\sum_g p_g J^{(g)}_{\delta/p_g}$ with zero for singletons. Every near minimizer has the stated within-group laws in centered coordinates. Indeed its excess is a sum of nonnegative within-group excesses and the average negative log of probability assigned to the true group. Every such term is nonnegative, so the average probability outside that group vanishes on training rows. The full probability vector on such a row is at $\ell^1$ distance twice this outside probability from its within-group softmax extended by zeros. The limiting training law is therefore the mixture with weights $p_g$ of these extended within-group laws, with a point mass at the correct vertex for singletons. It does not identify fresh probabilities across groups for arbitrary diverging fits.

\section{Symmetric classes}\label{sec:symmetry}

Suppose the paid marks are one vector $T\in E$ with the joint law of $(T,l)$ invariant under simultaneous permutations of the classes. An extra free intercept is optional. Assume~\eqref{eq:overlapclass} and full support of $T$, with finite second moment. For $t\ge0$ put
\begin{equation}\label{eq:marginshape}
 f(t)=\min_{b\in\R}
       \frac1r\E\dist^2(Z+bT,K_l(t\sqrt{1+b^2})),\qquad
 c(t)=\frac1r\E\dist^2(Z,K_l(t)).
\end{equation}
We use $c$ for real arguments of either sign. With no paid marks omit the minimization and set $b=0$.

\begin{corollary}[Equivalent normalizations]\label{cor:equivalentframes}
Both separation thresholds are $f(0)$. Above this threshold, the limiting maximum margin at squared norm $r$ is $t=f^{-1}(\delta)$. It is the same with the constraint that the matrix of paid coefficients have \emph{orthonormal columns}. With $b$ the minimizer at $t$ and $q=1/\sqrt{1+b^2}$, the scores on a training and a fresh row for any asymptotically maximizing fits converge in the senses of Theorem~\ref{th:jointmargin} to
\[
     q\Pi_{K_l(t/q)}(Z+bT),\qquad q(Z+bT)
\]
respectively, where $\Pi$ is Euclidean projection. The limiting intercept vanishes and the paid Gram is $I_r$ in contrast coordinates.
\end{corollary}

\begin{proof}
By uniqueness in Theorem~\ref{th:jointmargin} the limiting optimal Gram commutes with every permutation, the signal map intertwines the two copies of the permutation action, and the intercept is invariant. On $E$ any commuting endomorphism is scalar, as is seen by extending by zero on $\mathbf1$ and comparing diagonal and off-diagonal entries. Hence after scaling to norm $\sqrt r$ the noise Gram is $q^2 I$ with $q>0$, the signal coefficient is $bq I$ and the intercept is zero. For any such parameters the Euclidean row projection has scalar displacement moment by symmetry. It minimizes the trace, so its scalar test is necessary and sufficient. This gives~\eqref{eq:marginshape} and pins the displayed laws.

With paid marks the objective in $b$ is coercive since $\E\dist^2(\pm T,C_l)>0$ for each sign. It is convex by joint convexity of squared distance in the point and shift and monotonicity in the shift. The Gaussian average is strictly increasing in the shift and is strictly convex in $b$ even at $t=0$, by the positive conditional chance that both endpoints project to the vertex. Thus $f$ is continuous and strictly increasing by compact minimization. Bounded values would keep $b$ bounded by coercivity already at zero shift, forcing divergence as the required gap grows. For any attainable positive population margin at cost at most $r$, scaling the unique cost minimizer up to that budget gives a symmetric witness for at least that margin. Conversely each $b$ passing the scalar test gives a witness. This proves the inverse formula and gives the full threshold by sending $t$ down to zero. If a nontrivial grouping separates, the common refinement of all its permutations is the singleton partition. The thresholds of those permutations agree, giving equality of the two thresholds.

To achieve any strictly smaller positive margin with an exact frame, choose an intermediate margin at a slightly smaller ratio and reserve a positive fraction of noise columns. On the first block take the optimal normalized fit, which has Gram tending to $I$ in the paid variables. Multiply by a fixed $\lambda<1$ close to one. In the reserve with $p/n$ a constant in $(0,1)$, the Gaussian block $B$ admits an orthonormal $V$ with $\|BV\|_\infty$ bounded entrywise by a fixed constant with high probability. Indeed choose successive columns by normalizing vertices of $\{\|Bx\|_\infty\le1\}$ intersected with the orthogonal complement of earlier columns. At step $j$ at least $p-j+1$ rows are active, so the vertex norm is at least $\sqrt{p-j+1}/\|B\|_{\op}$. If $K$ is the paid Gram after scaling, append $V(I-K)^{1/2}$. The uniform change of the score pairs is at most $C\sqrt{1-\lambda^2}+o_p(1)$, which fits the remaining slack for fixed $\lambda$ close enough to one. This proves equality of limiting margins. Near maximizers have the asserted laws by rescaling to the unit-margin problem.
\end{proof}

For the equal-weight simplex mixture $T=\mu v_l+N$, $N\sim\N(0,I_r)$ independent of $l$, this becomes
\[
             f(t)=\min_{|x|<1}\frac{c(t-\mu x)}{1-x^2},
                   \qquad x=b/\sqrt{1+b^2}.
\]
At the optimal positive margin the limiting test error is $1-\E\Phi(N_0+\mu x)^{k-1}$ for $N_0\sim\N(0,1)$ and standard normal distribution function $\Phi$. A symmetric multinomial teacher, standard Gaussian $T$ and $\PP(l\mid T)\propto\exp(\mu T_l)$, uses~\eqref{eq:marginshape} directly.

In the null problem use independent standard normals $N_1,\ldots,N_k$. Removing a common score leaves distances unchanged, so
\[
           (k-1)c(t)=\E\min_a\left[(a+t-N_1)^2+
                             \sum_{j=2}^k(N_j-a)_+^2\right].
\]
For $k=2$, $c(t)=\E(t/\sqrt2-N_1)_+^2$. For $k=3$ the cone has angle $2\pi/3$ in the contrast plane. The two adjacent sectors of width $\pi/2$ project to rays and the remaining sector of width $\pi/3$ projects to the vertex. Since the mean squared radius is two,
\[
             2c(0)=\frac{2}{\pi}
               \left(\int_0^{\pi/2}\sin^2 u\,\dd u+\frac{\pi}{6}\right)
                    =\frac56,\qquad c(0)=\frac5{12}.
\] For fixed $t$, $c(t)\sim2\log k/k$ as $k$ increases after the dimension limit. Setting $a=\sqrt{2\log k}$ proves the upper bound by Gaussian tails. With high probability polynomially many competitors exceed $(1-\epsilon/2)\sqrt{2\log k}$ and $|N_1|=o(\sqrt{\log k})$. Thus $a\le(1-\epsilon)\sqrt{2\log k}$ would cost polynomially much, and above this value the first term gives the lower bound as $\epsilon\downarrow0$.

\section{Scope of verification}

All numbered results are proved in Lean, together with the formulas, constants and examples of Section~\ref{sec:symmetry}, the bounds for a rare third class and the limit of the fitted probabilities after the first split. The proofs are in version 2.0.0 of the companion \href{https://github.com/joshnunley/multinomial-separation/tree/v2.0.0}{\texttt{multinomial-separation}}, whose guide lists the Lean statement behind each result. They use only the three standard axioms of Lean and assume no cited theorem.

\lead{Statements with more detail.}
In some places the Lean statement says more than the text.
\begin{itemize}
\item In Theorems~\ref{th:rotation} and~\ref{th:cgmt} and in Corollary~\ref{cor:convexrotate} the errors are uniform. For each tolerance there is a size of the sample from which the bound holds for all domains and all losses or payoffs with the given constants.
\item Corollary~\ref{cor:equivalentframes} does not need full support of $T$. The invariance, a finite second moment, positive conditional probabilities of all labels and $T$ not almost surely zero suffice.
\item The limiting test error is computed for every law with symmetric classes. The formula with $\Phi$ is its value for the mixture.
\item When the marks are constant, full separation of any number of classes needs a ratio of at least the probability of the second most common class.
\end{itemize}

\lead{Where the Lean proof takes another route.}
The comparison in Section~\ref{sec:quadraticcomparison} is first proved with contractions in place of the frames $U$. A contraction is a frame times a positive semidefinite matrix, and that matrix can be absorbed into the second Gaussian matrix. The equations~\eqref{eq:logistic} are derived from first order variations of the optimal fit alone, without separating a convex set. The constant $5/12$ comes from the symmetries of the plane, which determine the second moments on the sectors without integrals over angles. The positivity principle of \citet{positive} and Brouwer's theorem are proved in the included files.

The remarks on related work are not part of the development. No numerical optimization, simulation or finite search enters a theorem.

\lead{Contributions.}
Joshua Nunley directed the research. OpenAI Codex (GPT-6) contributed extensively to the mathematical arguments, literature review, manuscript, Lean development and verification. Claude (Anthropic) formalized the results for random samples, their limits and the examples in Lean (97 of the 125 modules written for this paper), working from the written proofs by Codex, which also wrote the remaining modules. Model review is separate from human checking.

\begingroup
\small
\setlength{\bibsep}{3pt plus 1pt}

\endgroup

\end{document}